\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Roudneff's conjecture in dimension five},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C40; arXiv: math.CO},
  pdfkeywords={oriented matroids, complete cells, cyclic arrangements, pseudohyperplanes}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{eleven}{176}{%
  \ifstrequal{#1}{nine}{102}{%
  \ifstrequal{#1}{ten}{132}{%
  \textbf{[MISSING VAL: #1]}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{eleven}{one hundred seventy-six}{%
  \ifstrequal{#1}{nine}{one hundred two}{%
  \ifstrequal{#1}{ten}{one hundred thirty-two}{%
  \textbf{[MISSING WORD: #1]}}}}%
}

\title[Roudneff's conjecture in dimension five]{Roudneff's conjecture in dimension five}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}
\subjclass{MSC 2020: 52C40; arXiv: math.CO}

\keywords{oriented matroids, complete cells, cyclic arrangements, pseudohyperplanes}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/roudneff-conjecture-in-dimension-five}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A complete cell touches every wall in a facet. We prove that among arrangements of $n\ge d+1$ pseudohyperplanes in projective dimension $2\le d\le5$, only the cyclic arrangement maximizes the number of complete cells up to relabelling and reorientation. We use rank-$d+1$ oriented matroids without loops or parallel pairs, including nonuniform ones. In dimension five with $n\ge11$ the count is at most $\sum_{i=0}^3\binom{n-1}{i}$, with equality exactly in the cyclic case. For $d\ge3$ and $n\ge d+5$, a uniform noncyclic arrangement loses at least $d-1$ cells relative to the cyclic count or has a wall with both minors noncyclic. A finite search excludes a uniform noncyclic tie on ten walls in dimension five. For $d\ge3$, the uniform bound in dimension $d-1$ at all sizes at least $2d+1$ and the uniform bound with uniqueness at size $2d+1$ in dimension $d$ imply the bound with uniqueness without uniformity for $n\ge2d+1$. Lean~4 checks 23 of 23 claims overall in the oriented matroid model. Companion page and archive: \url{https://mathdiscoveries.org/results/roudneff-conjecture-in-dimension-five}.
\end{abstract}

\maketitle

\section{The complete-cell problem}
On ten walls in dimension five the deletion and contraction
ceilings for noncyclic minors add to the cyclic count,
$98+34=\val{ten}$. We rule out a tie in two steps. First, we recover
an alternating order from overlapping minors. Second, we use it
to reduce the search to extensions of eleven tables.

Write $r=d+1$. An arrangement means a rank-$r$ oriented matroid $M$
on $n$ elements in which each pair lies in a basis. This excludes loops
and parallel or antiparallel pairs. We call the arrangement simple when
every $r$-set is a basis, that is, when $M$ is uniform. The projective
interpretation uses the topological representation theorem of Folkman
and Lawrence \cite{representation,four}. A cell corresponds to a pair
of opposite topes. A wall bounds the cell exactly when reversing its sign
gives another tope. Write $\kappa(M)$ for the number of pairs with this
property at every wall.

Call $M$ cyclic if its chirotope takes the value $+1$ on every
strictly increasing $r$-tuple of labels
after relabelling, reorientation and a possible overall sign change.
These operations define our notion of isomorphism. Put
\[
 C_d(n)=\sum_{i=0}^{d-2}\binom{n-1}{i}
       +\binom{d}{n-d}+\binom{d-1}{n-d-1}.
\]
Binomial coefficients vanish outside their row.

\begin{theorem}[Complete cells]\label{thm:main}
For $2\le d\le5$ and $n\ge d+1$ every arrangement satisfies
$\kappa(M)\le C_d(n)$, with equality if and only if $M$ is cyclic.
\end{theorem}
\begin{corollary}\label{res:C2}
For every arrangement $M$ in dimension five with $n\ge11$,
\[
 \kappa(M)\le 1+(n-1)+\binom{n-1}{2}+\binom{n-1}{3},
\]
with equality if and only if $M$ is cyclic.
\end{corollary}
\begin{corollary}\label{res:C3}
In dimension five the bound $C_5(n)$ holds for every $n\ge6$.
At nine, ten and eleven walls its values
are $\val{nine}$, $\val{ten}$ and $\val{eleven}$.
\end{corollary}

\begin{theorem}[Propagation of equality]\label{thm:propagate}
Let $d\ge3$. Suppose the bound holds for all simple arrangements in
dimension $d-1$ on $m\ge2d+1$ walls and the bound with uniqueness holds
for simple arrangements in dimension $d$ on $2d+1$ walls. Then the
bound with uniqueness holds for all arrangements in dimension $d$ on
$n\ge2d+1$ walls. \end{theorem}
\begin{corollary}\label{res:C5}
The cyclic bound with uniqueness for every $d\ge2$ and
$n\ge d+1$ is equivalent to its restriction to $d+1\le n\le2d+1$
in every such dimension.
\end{corollary}

\paragraph{Prior work.}
Roudneff \cite{original} proposed the large-size bound.
Ramírez Alfonsín \cite{space} treated dimension three. Forge and
Ramírez Alfonsín \cite{count} counted the cyclic cells. Montejano and
Ramírez-Alfonsín \cite{lawrence} obtained the all-size bound for acyclic
Lawrence oriented matroids. Hernández-Ortiz, Knauer, Montejano and
Scheucher \cite{four} proved the dimension-four bound, proposed uniqueness
and asked whether one could restrict the sizes even with uniqueness.
Their finite dimension-four checks already separate the uniform cyclic
class on eight and nine labels.

Hernández-Ortiz, Knauer and Montejano \cite{neighbors} proved the
deletion and contraction inequality and a finite reduction for the
upper bound. Their cumulative count of $1$-neighborly reorientations
is $2\kappa$. Their computations give strictness for uniform rank six
on nine labels outside the alternating class. Their all-size rank-six
result from nine labels onward concerns $2$-neighborliness. The
asymptotic estimates of Hernández-Ortiz and Montejano \cite{asym}
address fixed rank and neighborliness. Here we treat the exact count
at every size in rank six and propagate uniqueness.

\section{Words and the equality case}
\begin{lemma}\label{res:C6a}
For $d\ge2$ and $n\ge d+1$, every cyclic arrangement is uniform and has $C_d(n)$ complete cells.
\end{lemma}
A tope is a full sign word that both agrees and disagrees with each
signed circuit on its support. Thus a complete word has at least two
agreements and two disagreements there. For a uniform chirotope $\chi$
the circuit on an ordered $(r+1)$-set has entries
$(-1)^i\chi(B\setminus\{b_i\})$ in the induced order, up to sign.
In particular the cyclic circuits alternate. A word contains an
alternating subsequence of length $r+1$ exactly when it changes sign
at least $r$ times. Fixing its first sign therefore identifies cyclic
topes up to opposition with sets of at most $d$ change positions
among $n-1$ gaps.

Reversing a letter toggles the adjacent gaps. Up to $d-2$ changes
always give a complete word. With $d-1$ changes the unused gaps must
be pairwise nonconsecutive. With $d$ changes they must also avoid
both ends. These conditions suffice by the same toggle test. Choosing
$k$ nonconsecutive sites on a path of $m$ sites gives
$\binom{m-k+1}{k}$ choices by subtracting $0,1,\ldots,k-1$ in order.
This gives precisely the two extra terms in $C_d(n)$. \begin{lemma}\label{res:C6b}
For $d\ge1$ and $n\ge2d+1$ the two extra terms vanish.
\end{lemma}
The lower index exceeds the upper one in each term.
\begin{lemma}\label{res:C6c}
For $d\ge2$ and $n\ge d+1$ real normals realize a cyclic arrangement.
\end{lemma}
Take the vectors $(1,t,\ldots,t^d)$ in increasing parameter order. Their ordered maximal minors are positive Vandermonde products.
\begin{lemma}\label{res:C6d}
Any two cyclic arrangements of the same size and rank are isomorphic.
\end{lemma}
Compose their changes of coordinates to the common increasing signature, inverting the second.
\paragraph{Removing degeneracies.}
\begin{lemma}\label{res:C15}
For a chirotope of rank $r\ge3$ taking the value $+1$ on every strictly
increasing $r$-tuple of labels, every full pattern on $r$ distinct labels extends to a complete word or one of its single flips.
\end{lemma}
\begin{lemma}\label{res:C10}
Let $d\ge2$ and $n\ge d+1$. If the uniform bound with uniqueness holds at this size, every nonuniform rank-$(d+1)$ chirotope has fewer than $C_d(n)$ complete pairs.
\end{lemma}
Perturb to a uniform chirotope retaining the old topes, as in the
uniform perturbation method \cite{perturb}. One can perturb element
$j$ toward $i$, keeping nonzero basis signs and filling zeros containing
$j$ by the signs with $i$ substituted there. This is the elementary
lexicographic perturbation. It preserves full topes and can add a basis
whenever a basis and a nonbasis differ by one exchange. The graph of
$r$-sets joined by exchanges is connected, so iteration suffices.

Every old complete word remains complete. If the perturbation is cyclic
and the original is nonuniform, a dependent $r$-set contains a circuit.
Prescribe its signed pattern on the support and fill the other positions
of that set arbitrarily. This pattern cannot occur on an old tope.
Yet any pattern on $r$ specified positions occurs on a cyclic complete
word or a single flip of one. Indeed, reduce to at most $r-3$ changes.
For an alternating pattern flip an interior letter. For $r-2$ changes
there is just one double run and a singleton run can be flipped.
Extend the reduced pattern constantly between successive specified
positions and at both ends. This proves the assertion. At least one
complete pair is therefore lost. It follows that every nonuniform
arrangement falls strictly below the cyclic count whenever cyclic
arrangements alone attain the uniform maximum.

\paragraph{Two starting cases.}
\begin{lemma}\label{res:C8}
Every uniform oriented matroid of corank at most two is cyclic.
\end{lemma}
 In the dual,
rank zero or one is immediate and in rank two one reorients vectors
into a half-plane and sorts them by angle. Duality preserves cyclicity
because the shuffle sign of a basis and its complement is a constant
times the product of the alternating label signs on the basis.
\begin{lemma}\label{res:C9}
A uniform rank-three arrangement with a complete cell is cyclic.
\end{lemma}
Reorient a complete word to all positive. Every circuit
then splits two against two. Contract the first label and order the
remaining vectors in the resulting acyclic rank-two arrangement.
For $1<i<j<k$ the circuit signs on $1,i,j,k$ are
$(\chi(i,j,k),-,+,-)$, forcing $\chi(i,j,k)=+$. Hence a uniform
noncyclic plane arrangement has no complete cell. This proves the
plane case, including degeneracies by perturbation.

\section{A strict alternative for two minors}
\begin{lemma}\label{res:C7b}
Deletion and contraction of any element give chirotopes and preserve uniformity when present.
\end{lemma}
Write $M\setminus h$ and $M/h$ for deletion and contraction.
For a noncoloop deletion restricts the basis signs, and for a nonloop
contraction appends the removed label to the tuple. Exchange is inherited
by restriction or by fixing the appended entry in both tuples, since
a repeated entry contributes zero. Nonvanishing follows from the existence
of a basis avoiding or containing the label respectively. For a coloop
both minors use the appended entry, and for a loop both use restriction.
These descriptions also give uniformity for uniform inputs.

Let $b_h$ count opposite pairs of complete deletion words with both extensions complete.
\begin{lemma}\label{res:C7a}
For uniform $M$ on at least two elements and any $h$,
\[
 \kappa(M)\le\kappa(M\setminus h)+b_h,\quad b_h\le\kappa(M/h).
\]
\end{lemma}
Restricting complete words gives complete
words of the deletion. A restricted word with both extensions complete
is complete in the contraction, since after any other flip both
extensions are still topes. Indeed a contraction tope is exactly a
word with both extensions topes, by the circuit test. Counting fibres
up to opposition gives the inequality of \cite{neighbors},
\[
 \kappa(M)\le\kappa(M\setminus h)+\kappa(M/h).
\]
\begin{lemma}\label{res:C7c}
Let $d\ge3$, $k\ge0$ and $m=d+1+k$. Then
\[
\begin{aligned}
 &C_d(m)+C_{d-1}(m)-C_d(m+1)\\
 &\qquad=\binom{d-1}{k}+\binom{d-2}{k-1}.
\end{aligned}
\]
\end{lemma}
Apply Pascal's identity to cancel the three sums, then expand
$\binom d{k+1}$ and $\binom d{k+2}$ along the previous row.
For $n\ge2d+2$ Pascal's identity gives equality between the corresponding
cyclic counts. At smaller sizes the correction terms matter.

\begin{lemma}\label{res:C13}
In alternating coordinates on $n\ge r+2$ labels of rank $r\ge2$,
inseparable pairs are exactly circular neighbours. The possible orders
are the rotations and reflections, with reorientation unique up to
a common sign for each order.
\end{lemma}
\begin{lemma}\label{res:C14a}
For a uniform rank-$r$ oriented matroid on $n\ge r+4$ labels, cyclicity of all deletions implies cyclicity.
\end{lemma}
\begin{lemma}\label{res:C14b}
For a uniform oriented matroid of rank $r\ge4$, cyclicity of all contractions implies cyclicity.
\end{lemma}
\begin{lemma}\label{lem:split}
Let $r\ge4$, $n\ge r+4$ and let $M$ be uniform and noncyclic.
Either $\kappa(M)\le C_{r-1}(n)-(r-2)$ or there is a label
whose deletion and contraction are both noncyclic.
\end{lemma}
\begin{proof}
We prove the four statements together. Uniform ranks at most two
are cyclic by the ordering argument above. First consider an alternating order on $m\ge r+2$ labels.
Two labels are neighbours on the circle exactly when the product of
their circuit signs is constant over circuits containing both. For
neighbours this follows from alternation. Otherwise select a label
from each intervening arc and exchange one for the other in a circuit
containing the pair. The remaining $r-2$ labels can be chosen outside
these four. The parity between the pair changes. Hence the circle is
determined up to reversal. A change of cut moves a last label to the
front, compensated by multiplying its basis sign factor by $(-1)^{r-1}$.
For a fixed order two valid reorientations differ by a constant sign,
by comparing bases differing in one element.

Choose any set $H$ of cyclic-deletion labels with
$4\le |H|\le r+1$. The gluing argument here also works for $r=3$.
There are at least three anchors outside $H$. Cut every deletion
order at the first anchor and choose its direction so the second
precedes the third. Normalize the first anchor's reorientation to
be positive. Each pair of orders restricts to the same circle on
$n-2\ge r+2$ labels. The anchors make the two linear orders agree.
The sign factors agree by the same normalization, then their global
signs agree by evaluating a common basis. Every triple survives some
deletion in $H$, so the resulting comparisons are transitive.
We have one alternating description on all bases missing a member of $H$.

If $|H|=r+1$, this covers every basis, contradicting noncyclicity.
Thus there are at most $r$ cyclic deletions. Apply the same argument
to the dual, where deleting a label amounts to dualizing a contraction.
At most $n-r$ contractions are cyclic when both ranks are at least
four. For the assertion about all contractions alone the dual rank
may be three, where the same gluing works, or at most two, already settled.
Unless the second conclusion holds, both bounds are attained and
the two sets partition the labels. Use the construction with $H$ the full set of cyclic deletions.
The only possible exceptional basis
is the set $D$ of cyclic-deletion labels. Its sign must be reversed.
If the circle contains $a,b,c,e$ in order with $a,c$ in $D$ and
$b,e$ outside, take $S=D\setminus\{a,c\}$. In the three-term relation
on $S$ and these four labels the crossing product changes sign and the
other two do not. In increasing order, the three terms are
\[
  [ab][ce],\quad -[ac][be],\quad [ae][bc],
\]
where $[xy]=\chi(S,x,y)$ with the same ordering of $S$.
Sorting past $S$ contributes the same product of signs to each term. All three signed terms then agree, a contradiction.

Thus $D$ is an interval. Cut so it occupies the first $r$ positions.
The alternating word on these positions followed by a constant tail
equal to its last letter ceases to be a tope. Any newly admitted
pair must have the opposite tail. Indeed only circuits containing $D$ change,
and each reverses just the sign at its extra label. A word alternating
on $D$ must now have every later sign opposite its last sign there.
This candidate has $r$ changes. A complete pair using it as centre or
neighbour is impossible. Such a centre has at least $r-2$ changes,
all among the first $r$ gaps, since a neighbour must reduce the count
to be an old tope. Flipping the middle of the first three tail letters
adds two changes and gives a different forbidden word. Meanwhile flipping
any interior letter of the original alternating block produces a formerly
complete word with $r-3$ changes adjacent to the lost word. These
$r-2$ distinct pairs disappear.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:propagate}]
Start with the assumed uniform equality case and use perturbation.
For larger sizes apply Lemma~\ref{lem:split} to a uniform noncyclic
arrangement. In the second alternative the deletion is strictly below
the maximum by induction and the contraction satisfies the assumed
lower-dimensional bound. Pascal's identity now gives strictness.
Perturbation finishes each size. For the equivalence start in the plane
and induct on dimension using the restricted assertion at each step.
The converse is restriction.
\end{proof}

\section{The finite comparison}
\begin{lemma}\label{res:C11}
For uniform noncyclic arrangements the following triples $(d,n,b)$
give upper bounds $\kappa\le b$.
\[
\begin{array}{ccc}
(3,7,5)&(3,8,6)&(3,9,7)\\
(4,8,28)&(4,9,34)&(4,10,43)\\
(5,9,98)&(5,10, 131)&(5,11, 174)
\end{array}
\]
\end{lemma}
\paragraph{Search certificate.}
Store one sign per increasing basis. In corank three a noncyclic
uniform table of rank at least four has a noncyclic contraction.
Indeed all contractions cyclic would give all deletions cyclic in
the rank-three dual. The gluing argument above works in rank three
on at least seven labels and would make the dual cyclic. Starting with
rank two on five labels we can thus extend one contraction at a time.
On six labels in rank three any contraction is cyclic. Fix it in
alternating order. At later steps choose the noncyclic contraction,
rename the contracted label last and put the contraction into its
listed form.

For each prescribed minor, branch on unknown signs of bases. Discard
a branch when known entries violate a three-term relation. Maintain the
set of words with first sign positive that could still be complete.
A circuit rules out words agreeing with it or its negative except at
most once. Even a partial circuit suffices once two agreements or two
disagreements have become impossible. Stop below the target count.
A further safe bound counts distinct surviving restrictions plus
the allowed contraction count, by the fibre argument. At a listed leaf
verify the permutation and sign factors on every basis. Both signs
of every split must be accounted for. These tests only need necessary
conditions on actual chirotopes.

The cyclic table is always allowed as a separate terminal case.
For noncyclic inputs it is automatically excluded. The resulting covering lists for noncyclic tables in ranks three,
four and five on six, seven and eight elements have lengths three,
ten and $134$. No irredundancy is needed. The last list gives at most
$28$ cells. In rank six on nine elements the target is $98$.
Eleven listed tables cover every noncyclic case reaching the target,
and each has at most $98$ cells. Finally prescribe each such table
as a deletion on adding a tenth element. With a contraction ceiling
of $34$, no extension reaches $\val{ten}$.

In \texttt{Classes.lean} the sign of a basis $B$ is the bit
at index $\sum_{i\in B}2^i$, numbering labels from zero.
Read a circuit by omitting one label at a time and alternating
the signs. The word test checks counts on individual tables.
For coverage the checker retains the known signs, surviving words
and pending branches. Each split saves its sibling, and closing
one branch leaves the others to check. Acceptance exhausts the stack.

In \texttt{Small.lean}, \texttt{class\_six} obtains the list by
contraction. For each listed deletion, \texttt{run\_last} in
\texttt{Certificates.lean} supplies the search checked by
\texttt{six\_\allowbreak{}ten\_\allowbreak{}last} using deletion soundness.
The three contraction extensions after rank three fix the sign of a
basis avoiding the last label. Indeed reorienting that label and changing
the global sign preserves the prescribed contraction and toggles all
other bases. In the final deletion extension one may reorient the new
label alone. These normalizations never remove an isomorphism class.
The rank-four ceiling uses a direct check by dual rank-three
tables in \texttt{Rank\penalty5000{}Four.lean} and \texttt{Seven.lean}.

\begin{proof}[Proof of Lemma~\ref{res:C11} and Theorem~\ref{thm:main}]
It suffices to check uniform noncyclic arrangements through $2d+1$
by Theorem~\ref{thm:propagate}, proceeding in increasing dimension.
Corank at most two and the plane were settled above.
The finite comparison gives at most five cells in rank four on seven
elements, against seven cyclically. Lemma~\ref{lem:split} and the plane
case then give at most six on eight elements and seven on nine.

In rank five on eight labels the ceiling $28$ is below $C_4(8)$.
On nine it is at most $\max\{C_4(9)-3,28+6\}=34$.
On ten it is at most $\max\{C_4(10)-3,34+7\}=43$.
This extra size is needed for the next dimension.

In rank six on nine labels we have $98<C_5(9)$. On ten the first
alternative loses at least four cells. Otherwise the contraction has
at most $34$. If the deletion has fewer than $98$, the sum is at
most $131$. At equality in the deletion bound the last extension check
gives the same strict conclusion. On eleven the upper bound is
$\max\{C_5(11)-4,\,131+43\}=174$. The cyclic construction attains
the stated maxima.
\end{proof}

\paragraph{Real arrangements.} For a family of real normals let $\chi$ denote its determinant signs.
\begin{lemma}\label{res:S1}
If some maximal minor is nonzero, $\chi$ is a chirotope.
\end{lemma}
\begin{lemma}\label{res:S2}
Under the same hypothesis a word is a tope of $\chi$ exactly when all its entries are nonzero and are the signs of scalar products with one common vector.
\end{lemma}
Alternation and exchange follow from the determinant expansion
expressing a product of two minors as the sum over single exchanges.
For the second statement multiply the normals by the prescribed signs.
A common strictly positive functional excludes a nonnegative nonzero
dependence by taking its scalar product. Conversely, if the origin
lies outside their convex hull, the closest point of that hull to the
origin gives such a functional by minimizing squared norm on each
segment from it. If the origin lies inside, a minimal convex representation
of zero gives a positive circuit, contradicting the tope test.
An empty family has the empty sign word directly.

\paragraph{Scope.}
Higher dimensions still require the lower-dimensional bound.
We make no claim about the general second maximum. The topological
representation theorem lies outside the formal comparison.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Roudneff\penalty5000{}Conjecture\penalty5000{}Dim} ($576$ public declarations axiom-checked in the sealed snapshot, plus $25$ generated lemmas; $573$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $23$ of $23$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 23/23 exact (automated check only). Witness module (Sanity.lean via RoudneffConjectureDim/receipt.json): 20 of 20 binder-inhabitation checks and 1 standalone sanity check checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($24$ definitions ($5$ core + $19$ supporting), $23$ theorem signatures), $20$ of $20$ binder-inhabitation checks and $1$ standalone sanity check checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/roudneff-conjecture-in-dimension-five}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}25-\allowbreak{}000071}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Complete cells & Lean Kernel & \texttt{Roudneff\penalty5000{}Conjecture\penalty5000{}Dim.\allowbreak{}theorem\_\allowbreak{}A} \\
Corollary~\ref{res:C2}: Dimension five above the threshold & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}dimension\_\allowbreak{}five} \\
Corollary~\ref{res:C3}: Dimension five at all sizes & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}dimension\_\allowbreak{}five\_\allowbreak{}small} \\
Theorem~\ref{thm:propagate}: Propagation of equality & Lean Kernel & \texttt{Roudneff\penalty5000{}Conjecture\penalty5000{}Dim.\allowbreak{}theorem\_\allowbreak{}B} \\
Corollary~\ref{res:C5}: Restriction to small sizes & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}small\_\allowbreak{}cases\_\allowbreak{}suffice} \\
Lemma~\ref{res:C6a}: Cyclic word count & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cyclic\_\allowbreak{}count} \\
Lemma~\ref{res:C6b}: Vanishing correction terms & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cell\allowbreak{}Bound\_\allowbreak{}large} \\
Lemma~\ref{res:C6c}: Moment curve realization & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cyclic\_\allowbreak{}exists} \\
Lemma~\ref{res:C6d}: Cyclic isomorphism & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cyclic\_\allowbreak{}unique} \\
Lemma~\ref{res:C15}: Extending a prescribed pattern & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}pattern\_\allowbreak{}extends} \\
Lemma~\ref{res:C10}: Strict loss under degeneration & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}nonsimple\_\allowbreak{}lt} \\
Lemma~\ref{res:C8}: Low corank classification & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}low\_\allowbreak{}corank\_\allowbreak{}cyclic} \\
Lemma~\ref{res:C9}: Plane arrangements & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}plane\_\allowbreak{}cyclic} \\
Lemma~\ref{res:C7b}: Minors and uniformity & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}minors\_\allowbreak{}chirotope} \\
Lemma~\ref{res:C7a}: Counting double extensions & Lean Kernel & \texttt{Roudneff\penalty5000{}Conjecture\penalty5000{}Dim.\allowbreak{}recursion} \\
Lemma~\ref{res:C7c}: Pascal correction & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cell\allowbreak{}Bound\_\allowbreak{}pascal} \\
Lemma~\ref{res:C13}: Recovery of the cyclic order & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}cyclic\_\allowbreak{}order} \\
Lemma~\ref{res:C14a}: Gluing cyclic deletions & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}glue\_\allowbreak{}deletions} \\
Lemma~\ref{res:C14b}: Gluing cyclic contractions & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}glue\_\allowbreak{}contractions} \\
Lemma~\ref{lem:split}: Strict loss or two noncyclic minors & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}noncyclic\_\allowbreak{}step} \\
Lemma~\ref{res:C11}: Finite noncyclic ceilings & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}finite\_\allowbreak{}bounds} \\
Lemma~\ref{res:S1}: Determinant signs & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}signs\_\allowbreak{}chirotope} \\*
Lemma~\ref{res:S2}: Realization of topes & Lean Kernel & \texttt{Roudneff\allowbreak{}Conjecture\allowbreak{}Dim.\allowbreak{}tope\_\allowbreak{}iff\_\allowbreak{}point} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
The companion dossier identifies the Lean statements for all 23
comparisons. Replaying \texttt{finite\_\allowbreak{}bounds} checks the certificates
for Lemma~\ref{res:C11}. With contraction count at most $34$, no
extension of the eleven listed deletions reaches $\val{ten}$ cells.
The ceiling $174$ follows by the two-minor argument, without a search
on eleven labels. The script \texttt{compute.py} checks only the
three cyclic counts. AI systems developed
the proofs and wrote this paper. No human mathematician has yet refereed the proof.

\end{document}